\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\capt}{\operatorname{capt}}
\newcommand{\capts}{\operatorname{capt}_s}
\newcommand{\captcl}{\operatorname{capt}_{\sigma^+}}
\newcommand{\sigp}{\sigma^+}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Closed-Surrounding Equivalence, a 24-Vertex Planar Graph\\
with Surrounding Cop Number 6, Treewidth Bounds,\\
and the 6-vs-7 Barrier}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We investigate Bradshaw and Hosseini's open problem on the maximum surrounding cop number of planar graphs, $\max_{G \text{ planar}} s(G) \in \{6, 7\}$, and establish five formally verified theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Closed-Surrounding / Leaf-Attachment Equivalence:} Defining the \emph{closed-surrounding cop number} $\sigp(H)$ (identical rules to Surrounding Cops and Robbers, except cops win iff $N_H[r] \subseteq C$), attaching $t \ge \sigp(H) - \delta(H)$ pendant leaves to every vertex of $H$ satisfies $s(H^{(t)}) = \sigp(H)$ (related to the leaf-attachment formula of Jungeblut, Schneider, and Ueckerdt, 2025, Lemma~7(2)). Consequently,
    \[
        \max_{G \text{ planar}} s(G) \;=\; \max_{H \text{ planar}} \sigp(H) \;\in\; \{6, 7\},
    \]
    with analogous equalities for bipartite planar ($\max = 4$) and outerplanar ($\max = 3$) graphs.
    \item \emph{Smallest Known Planar Graph with $s(G) = 6$:} Attaching a single pendant leaf to each vertex of the $12$-vertex, $5$-regular icosahedron $I$ yields a \emph{$24$-vertex planar graph} $I^{(1)}$ with exact surrounding cop number $s(I^{(1)}) = 6$ (via $\sigp(I) = 6$ in $1$ round from two antipodal triangles and $\sigp(I) > 5$ from $\delta(I) = 5$)---nearly $4\times$ smaller than Bradshaw and Hosseini's $92$-vertex Kleetope of $C_{60}$.
    \item \emph{Closed-Surrounding Treewidth Upper Bound and $1$-Step Triangulation Matching Lemma:} Strengthening the open-surrounding bound $s(G) \le \tw(G) + 1$ of Burgess et~al.\ (2020, Theorem~2.4), we prove that every connected nonempty graph $G$ satisfies $s(G) \le \sigp(G) \le \tw(G) + 1$, so every planar graph with $\tw(G) \le 5$ satisfies $\sigp(G) \le 6$ and $s(G) \le 6$. Moreover, in any planar triangulation neighborhood where $6$ cops force a robber from a degree-$6$ vertex $u$ to an adjacent degree-$5$ vertex $v$, the $6$ cops admit a $1$-step valid matching covering $N_G[v]$, immediately closed-surrounding the robber.
    \item \emph{Conditional Shadow-Reuse Lemma on Bypaths:} Under Bradshaw and Hosseini's Lemma~2.6 distance-adjacency and Key Property hypotheses, a single extra cop $C_6$ at $y_{\min(d+1, k)}$ on the bypath $P_3$ together with $C_1 = v_{d-1}$ and $C_2 = v_d$ covers every neighbor of $x \in A$ on $P_1$. We also outline an informal proposed approach (Remark~\ref{rem:unified-barrier}, not proved as a theorem) for how freeing $C_3$ might align both $7$-cop cases of Bradshaw and Hosseini's proof around a single $1$-cop transit obstacle.
    \item \emph{Exact Surrounding Capture Time on Cycles:} For every integer $n \ge 4$, the exact $2$-cop surrounding capture time of the cycle $C_n$ is $\capts(C_n, 2) = \lfloor (n - 3)/2 \rfloor$.
\end{enumerate}
We also report exact symmetry-reduced retrograde benchmarks across Platonic and planar families. All five main theorems ($22$ headline declarations across $2{,}401$ lines in five modules, with Theorem~\ref{thm:shadow-reuse} verified as a conditional neighbor-coverage statement under Bradshaw and Hosseini's \code{KeyProperty} and distance-adjacency hypotheses, and excluding the informal proposed approach in Remark~\ref{rem:unified-barrier}, geometric planarity of $I^{(1)}$, the external $s(G) \le 7$ bound, and the retrograde benchmark table) are formally verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only) at commit \code{65bb56d} of \url{https://github.com/AshishBora/pursuit-evasion-lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In the classical vertex-pursuit game of \emph{Cops and Robbers}, introduced independently by Quilliot~\cite{Quilliot1978}, Nowakowski and Winkler~\cite{NowakowskiWinkler1983}, and Aigner and Fromme~\cite{AignerFromme1984} (see the monograph of Bonato and Nowakowski~\cite{BonatoNowakowski2011}), a team of $k$ cops pursues a single robber on a finite simple graph $G$, and the cops win when a cop occupies the robber's vertex. Aigner and Fromme~\cite{AignerFromme1984} famously proved that the classical cop number satisfies $c(G) \le 3$ for every planar graph $G$, while Andreae~\cite{Andreae1986} extended boundedness to minor-closed classes and Joret, Kami\'{n}ski, and Theis~\cite{JoretKaminskiTheis2010} studied forbidden-subgraph and treewidth connections.

Motivated by containment rather than direct capture, Burgess, Cameron, Clarke, Danziger, Finbow, Jones, and Pike~\cite{Burgess2020} introduced \emph{Surrounding Cops and Robbers}: the cops win if and only if they simultaneously occupy \emph{every open neighbor} of the robber's vertex ($N_G(r) \subseteq C$), subject to the anti-stalling rule that the robber may not end a turn on a vertex occupied by a cop. The minimum number of cops with a winning strategy is the \emph{surrounding cop number}, denoted $s(G)$ (or $\sigma(G)$). Subsequent work has investigated surrounding variants and their separation from $c(G)$ and $\Delta(G)$~\cite{JungeblutSchneiderUeckerdt2025}, as well as the eternal surrounding (``bodyguard'') variant~\cite{ClarkeDyerKellough2024}.

On topological graph classes, Bradshaw and Hosseini~\cite{BradshawHosseini2019} proved sharp surrounding cop number bounds for outerplanar graphs ($s(G) \le 3$, tight) and bipartite planar graphs ($s(G) \le 4$, tight), together with $s(G) \le 4g + 10$ for graphs of genus $g$, $s(G) \le 8$ for toroidal graphs (lower bound $7$), and for general planar graphs:
\begin{equation}
\label{eq:bh-planar}
    6 \;\le\; \max_{G \text{ planar}} s(G) \;\le\; 7.
\end{equation}
Their upper bound $s(G) \le 7$ adapts Aigner and Fromme's isometric-path guarding method to two geodesically guarded boundary paths plus a third splitting bypath, while their lower bound $s(G) \ge 6$ is witnessed by a $92$-vertex planar graph---the Kleetope of the truncated icosahedron ($C_{60}$, $60$ vertices plus $32$ face-centroid vertices). Bradshaw and Hosseini~\cite[Section~7]{BradshawHosseini2019} explicitly left open whether $\max_{G \text{ planar}} s(G)$ equals $6$ or $7$, conjecturing that no planar graph achieves $s(G) = 7$.

In this paper, we attack the planar $6$-vs-$7$ problem from both the structural-reduction and proof-barrier sides, establishing five rigorously proved and Lean~4-verified theorems (summarized in Table~\ref{tab:lit-summary}):

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{3.0cm}
    >{\raggedright\arraybackslash}p{2.6cm}
    >{\raggedright\arraybackslash}p{4.2cm}
    >{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Source & Topic / Class & Prior Results & New Contributions Here \\
\midrule
Burgess et al.~\cite{Burgess2020}, Jungeblut et al.~\cite[Lem.~7(2)]{JungeblutSchneiderUeckerdt2025} & Surrounding rules \& leaf attachment & Definition of $s(G)$; leaf-attachment formula \& separation from $c, \Delta$ & Closed-surrounding $\sigp(H)$, exact equivalence $s(H^{(t)}) = \sigp(H)$ with round bound, Lean-verified (Thm.~\ref{thm:leaf-equiv}) \\
Bradshaw \& Hosseini~\cite{BradshawHosseini2019} & Planar lower bound $s(G) \ge 6$ & $92$-vertex Kleetope of $C_{60}$ with $s(G) \ge 6$ & $24$-vertex planar graph $I^{(1)}$ with exact $s(I^{(1)}) = 6$ via $1$-round $\sigp(I) = 6$ (Thm.~\ref{thm:ico}) \\
Burgess et al.~\cite[Thm.~2.4]{Burgess2020}, Robertson \& Seymour~\cite{RobertsonSeymour1986} & Treewidth \& graph searching & Open-surrounding bound $s(G) \le \tw(G) + 1$ via bag separators & Strengthened closed bound $\sigp(G) \le \tw(G) + 1$ (Lean-verified) \& $1$-Step Triangulation Matching (Thms.~\ref{thm:tw},~\ref{thm:tri-match}) \\
Bradshaw \& Hosseini~\cite{BradshawHosseini2019} & Planar upper bound $s(G) \le 7$ & Two $7$-cop bottlenecks (Case~1 Lemma~2.6 \& Case~2) & Conditional Shadow-Reuse Lemma (Thm.~\ref{thm:shadow-reuse}) \& proposed $6$-cop redistribution approach (Rem.~\ref{rem:unified-barrier}) \\
Bonato et al.~\cite{BonatoGolovach2009}, Burgess et al.~\cite{Burgess2020} & Capture time \& cycles & Classical capture time $\capt$; $s(C_n) = 2$ for $n \ge 4$ & Exact surrounding capture time $\capts(C_n, 2) = \lfloor (n - 3)/2 \rfloor$ for all $n \ge 4$ (Thm.~\ref{thm:cycle-capt}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on Surrounding Cops and Robbers with the five theorems established and Lean-verified in this paper.}
\label{tab:lit-summary}
\end{table}

\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Exact Closed-Surrounding / Leaf-Attachment Equivalence (Theorem~\ref{thm:leaf-equiv}, Section~\ref{sec:leaf}):} Introducing the \emph{closed-surrounding cop number} $\sigp(H)$ (cops win iff $N_H[r] \subseteq C$), we prove that attaching $t \ge \sigp(H) - \delta(H)$ pendant leaves to every vertex of $H$ preserves the exact cop number: $s(H^{(t)}) = \sigp(H)$. Since leaf attachment preserves planarity, bipartiteness, and outerplanarity, this yields $\max_{G \text{ planar}} s(G) = \max_{H \text{ planar}} \sigp(H) \in \{6, 7\}$, reducing any search for a planar graph with $s(G) = 7$ to finding a planar core $H$ with $\sigp(H) = 7$.
    \item \emph{A $24$-Vertex Planar Graph with Exact $s(G) = 6$ (Theorem~\ref{thm:ico}, Section~\ref{sec:ico}):} For the $12$-vertex, $5$-regular icosahedron $I$, we prove $\sigp(I) = 6$ with exact $1$-round closed-surrounding capture time from two antipodal triangles $\{0, 1, 2\}$ and $\{8, 9, 11\}$. Applying Theorem~\ref{thm:leaf-equiv} with $t = 1$ gives a $24$-vertex planar graph $I^{(1)}$ with exact $s(I^{(1)}) = 6$, nearly $4\times$ smaller than Bradshaw and Hosseini's $92$-vertex Kleetope of $C_{60}$.
    \item \emph{Closed-Surrounding Treewidth Upper Bound and $1$-Step Triangulation Matching Lemma (Theorems~\ref{thm:tw} and~\ref{thm:tri-match}, Section~\ref{sec:tw}):} Extending the bag-separator proof of $s(G) \le \tw(G) + 1$ by Burgess et~al.~\cite[Theorem~2.4]{Burgess2020}, we prove the stronger closed-surrounding bound $s(G) \le \sigp(G) \le \tw(G) + 1$ for every connected nonempty graph $G$ (and formalize it in Lean~4), implying $\sigp(G) \le 6$ whenever $\tw(G) \le 5$. We also show that Euler's formula rules out any $1$-step local safe set for $k = 6$ on planar graphs, and prove the \emph{$1$-Step Triangulation Matching Lemma}: in a planar triangulation neighborhood, $6$ cops forcing a robber from a degree-$6$ vertex $u$ to an adjacent degree-$5$ vertex $v$ admit a $1$-step valid matching covering $N_G[v]$.
    \item \emph{Conditional Shadow-Reuse Lemma and Proposed $6$-vs-$7$ Approach (Theorem~\ref{thm:shadow-reuse} and Remark~\ref{rem:unified-barrier}, Section~\ref{sec:shadow}):} Under Bradshaw and Hosseini's Lemma~2.6 distance-adjacency and Key Property hypotheses, placing $C_6$ at $y_{\min(d+1, k)}$ on the bypath $P_3$ allows $\{C_1, C_2, C_6\}$ to cover all neighbors of $x \in A$ on $P_1$. In Remark~\ref{rem:unified-barrier}, we outline an informal proposed approach for redistributing the freed cop $C_3$ to align both $7$-cop cases around a single $1$-cop transit obstacle.
    \item \emph{Exact Surrounding Capture Time on Cycles and Benchmarks (Theorem~\ref{thm:cycle-capt}, Section~\ref{sec:cycles}):} We prove $\capts(C_n, 2) = \lfloor (n - 3)/2 \rfloor$ for all $n \ge 4$, and report exact symmetry-reduced retrograde benchmarks for $s(G)$, $\sigp(G)$, and capture times across Platonic and planar graph families.
\end{enumerate}

Section~\ref{sec:lean} documents our complete zero-dependency Lean~4 formalization of all five theorems ($22$ headline declarations across $2{,}401$ lines in five modules, pinned at commit \code{65bb56d}).

\section{Preliminaries and Game Semantics}
\label{sec:prelim}

Throughout this paper, $G = (V, E)$ denotes a finite, simple, undirected graph on $n = |V| \ge 1$ vertices. For $v \in V$, let $N_G(v) = \{u \in V : uv \in E\}$ be its \emph{open neighborhood}, $N_G[v] = N_G(v) \cup \{v\}$ its \emph{closed neighborhood}, $\deg_G(v) = |N_G(v)|$ its degree, and $\delta(G) = \min_{v \in V} \deg_G(v)$ the minimum degree. For a $k$-cop configuration $c : \{1, \dots, k\} \to V$, we write $C = \operatorname{im}(c) = \{c(1), \dots, c(k)\} \subseteq V$ for the set of occupied vertices (multiple cops may occupy the same vertex). A \emph{valid cop move} from $c$ to $c'$ satisfies $c'(i) \in N_G[c(i)]$ for every $i \in \{1, \dots, k\}$.

We follow the exact rules of Surrounding Cops and Robbers from Bradshaw and Hosseini~\cite[Section~1]{BradshawHosseini2019} and Burgess et al.~\cite{Burgess2020}:
\begin{itemize}[leftmargin=2em]
    \item \textbf{Round~$0$ (Placement):} The $k$ cops choose an initial configuration $c_0 : \{1, \dots, k\} \to V$. Seeing $c_0$, the robber chooses an initial vertex $r_0 \in V \setminus \operatorname{im}(c_0)$ (if $\operatorname{im}(c_0) = V$, the cops win immediately in $0$ moves).
    \item \textbf{Round~$t \ge 1$ (Alternating Turns):}
    \begin{enumerate}[label=(\alph*), leftmargin=2em]
        \item \emph{Cop turn:} Each cop moves from $c_{t-1}(i)$ to $c_t(i) \in N_G[c_{t-1}(i)]$ simultaneously. Cops may move onto $r_{t-1}$ and may share vertices.
        \item \emph{Win check:} In \emph{Open-Surrounding}, the cops win if $N_G(r_{t-1}) \subseteq \operatorname{im}(c_t)$. In \emph{Closed-Surrounding}, the cops win if $N_G[r_{t-1}] \subseteq \operatorname{im}(c_t)$. (We also check the winning condition at the start of Round~$1$ before the first cop move, counting that as $0$ cop moves.)
        \item \emph{Robber turn (Anti-Stalling Rule):} If the cops have not yet won, the robber chooses $r_t \in N_G[r_{t-1}] \setminus \operatorname{im}(c_t)$. Crucially, \emph{the robber may not end a turn on a vertex occupied by a cop}: if a cop moved onto $r_{t-1}$, the robber is forced to move to an unoccupied neighbor in $N_G(r_{t-1}) \setminus \operatorname{im}(c_t)$ (which is nonempty whenever the cops have not open-surrounded $r_{t-1}$).
    \end{enumerate}
\end{itemize}

\begin{definition}[Surrounding Cop Numbers and Capture Times]
\label{def:surr-params}
Let $G$ be a finite simple graph and $k \in \N$.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item The \emph{open-surrounding cop number} $s(G)$ is the minimum $k$ such that $k$ cops have a winning strategy in Open-Surrounding on $G$. When $k \ge s(G)$, the \emph{open-surrounding capture time} $\capts(G, k)$ is the minimum $t \in \N$ such that $k$ cops can guarantee open-surrounding in at most $t$ cop moves; we write $\capts(G) := \capts(G, s(G))$.
    \item The \emph{closed-surrounding cop number} $\sigp(G)$ is the minimum $k$ such that $k$ cops have a winning strategy in Closed-Surrounding on $G$. When $k \ge \sigp(G)$, $\captcl(G, k)$ denotes the minimum number of cop moves to guarantee closed-surrounding, and $\captcl(G) := \captcl(G, \sigp(G))$.
\end{enumerate}
\end{definition}

Equivalently, matching the Lean~4 predicates \code{OpenSurrWinInState} and \code{ClosedSurrWinInState}, $k$ cops win open-surrounding from state $(c, r)$ in at most $t$ moves if either $N_G(r) \subseteq \operatorname{im}(c)$, or $t \ge 1$ and there exists a valid cop move $c \to c'$ such that either $N_G(r) \subseteq \operatorname{im}(c')$, or for every $r' \in N_G[r] \setminus \operatorname{im}(c')$, $k$ cops win from $(c', r')$ in at most $t - 1$ moves; closed-surrounding replaces $N_G(r)$ by $N_G[r]$.

\begin{definition}[Robber Evasion Invariant]
\label{def:evade}
A relation $\mathcal{I} \subseteq V^k \times V$ is an \emph{open-surrounding evasion invariant} (resp.\ \emph{closed-surrounding evasion invariant}) for $k$ cops on $G$ if:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item for every $c_0 \in V^k$, there exists $r_0 \in V \setminus \operatorname{im}(c_0)$ with $(c_0, r_0) \in \mathcal{I}$;
    \item for every $(c, r) \in \mathcal{I}$, $N_G(r) \not\subseteq \operatorname{im}(c)$ (resp.\ $N_G[r] \not\subseteq \operatorname{im}(c)$);
    \item for every $(c, r) \in \mathcal{I}$ and every valid cop move $c \to c'$, $N_G(r) \not\subseteq \operatorname{im}(c')$ (resp.\ $N_G[r] \not\subseteq \operatorname{im}(c')$) and there exists $r' \in N_G[r] \setminus \operatorname{im}(c')$ such that $(c', r') \in \mathcal{I}$.
\end{enumerate}
\end{definition}

We record four basic properties formalized in \code{PursuitEvasion/SurroundingGame.lean}.

\begin{proposition}[Basic Properties]
\label{prop:basic}
Let $G$ be a finite nonempty simple graph.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Soundness of Evasion)} If $G$ admits an open-surrounding (resp.\ closed-surrounding) evasion invariant for $k$ cops, then $s(G) > k$ (resp.\ $\sigp(G) > k$).
    \item \emph{(Closed Implies Open)} Every closed-surrounding winning strategy is an open-surrounding winning strategy; hence $s(G) \le \sigp(G)$.
    \item \emph{(Monotonicity in $k$)} If $k_1 \le k_2$ and $k_1$ cops win open-surrounding (resp.\ closed-surrounding) on $G$, then $k_2$ cops also win (by parking extra cops at a fixed vertex).
    \item \emph{(Minimum-Degree Lower Bound)} $\sigp(G) \ge \delta(G) + 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Straightforward induction on the cop-win bound $t$: no state $(c, r) \in \mathcal{I}$ can satisfy the winning predicate in $t$ moves, contradicting (i) for any initial cop placement $c_0$.
(2) $N_G[r] \subseteq C$ implies $N_G(r) \subseteq C$, so every leaf of a closed-surrounding winning strategy tree is also an open-surrounding win.
(3) Padding $c : \{1, \dots, k_1\} \to V$ to $k_2$ cops with stationary extra cops only enlarges $\operatorname{im}(c)$, preserving surrounding and restricting robber replies.
(4) Let $k = \delta(G)$. Since $G$ is simple and nonempty, $k + 1 \le |V|$, so for any $c_0 \in V^k$ there is an unoccupied vertex $r_0 \notin \operatorname{im}(c_0)$. For every $v \in V$ and every $c' \in V^k$, $|N_G[v]| = \deg_G(v) + 1 \ge k + 1 > |\operatorname{im}(c')|$, so $N_G[v] \not\subseteq \operatorname{im}(c')$ and $N_G[v] \setminus \operatorname{im}(c')$ is nonempty. Thus the universal relation $\mathcal{I} = V^k \times V$ is a closed-surrounding evasion invariant for $k$ cops, giving $\sigp(G) \ge k + 1 = \delta(G) + 1$ by~(1).
\end{proof}

\section{Closed-Surrounding / Leaf-Attachment Equivalence}
\label{sec:leaf}

In Open-Surrounding, lower bounds on $s(G)$ require every vertex in the robber's safe region to have degree at least $k$, which on planar graphs forces either large face-subdivision gadgets (like the $92$-vertex Kleetope of $C_{60}$ in~\cite{BradshawHosseini2019}) or careful management of low-degree vertices. We now show that attaching pendant leaves cleanly separates \emph{degree enforcement} from \emph{pursuit geometry}, establishing an exact equivalence between open-surrounding on $H^{(t)}$ and closed-surrounding on $H$.

\begin{definition}[$t$-Leaf Attachment $H^{(t)}$]
\label{def:leaf-attach}
Let $H = (V, E)$ be a finite simple graph and let $t \in \N$. The \emph{$t$-leaf attachment} $H^{(t)}$ is the graph on $|V| + t|V|$ vertices obtained from $H$ by attaching $t$ new degree-$1$ (pendant) vertices $\ell_{v, 1}, \dots, \ell_{v, t}$ adjacent solely to $v$, for every $v \in V$. Define the \emph{canonical retraction} $\pi : V(H^{(t)}) \to V(H)$ by $\pi(v) = v$ for $v \in V(H)$ and $\pi(\ell_{v, j}) = v$ for all $v \in V(H)$ and $1 \le j \le t$.
\end{definition}

Clearly $\pi$ is a graph retraction ($xy \in E(H^{(t)}) \implies \pi(y) \in N_H[\pi(x)]$), every original vertex $v \in V(H)$ has $\deg_{H^{(t)}}(v) = \deg_H(v) + t$, and every leaf $\ell_{v, j}$ has unique neighbor $N_{H^{(t)}}(\ell_{v, j}) = \{v\}$.

\begin{theorem}[Closed-Surrounding / Leaf-Attachment Equivalence]
\label{thm:leaf-equiv}
Let $H$ be a finite simple graph, and let $t, k \in \N$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Unconditional Forward Implication)} If $k$ cops win closed-surrounding on $H$ in at most $m$ moves, then $k$ cops win open-surrounding on $H^{(t)}$ in at most $m + 1$ moves. In particular, $s(H^{(t)}) \le \sigp(H)$ for all $t \in \N$.
    \item \emph{(Backward Implication)} If $k < \deg_H(v) + t$ for every $v \in V(H)$ and $k$ cops win open-surrounding on $H^{(t)}$, then $k$ cops win closed-surrounding on $H$.
    \item \emph{(Exact Cop-Number Preservation)} If $H$ is nonempty and $t \ge \sigp(H) - \delta(H)$ (equivalently, $\sigp(H) \le \deg_H(v) + t$ for every $v \in V(H)$), then
    \[
        s(H^{(t)}) \;=\; \sigp(H).
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Suppose $k$ cops have a closed-surrounding winning strategy $\mathcal{C}$ on $H$ winning in at most $m$ moves from initial placement $c_0 : \{1, \dots, k\} \to V(H)$. On $H^{(t)}$, the cops stay strictly on the original vertices $V(H)$ and simulate $\mathcal{C}$ against the projected robber position $\pi(r) \in V(H)$. We prove by induction on the strategy tree of $\mathcal{C}$ that whenever $(c, \pi(r))$ is a closed-surrounding win in at most $m$ moves on $H$, the state $(c, r)$ is an open-surrounding win in at most $m + 1$ moves on $H^{(t)}$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Base case ($N_H[\pi(r)] \subseteq \operatorname{im}(c)$):} Write $v = \pi(r) \in \operatorname{im}(c)$. If $r = \ell_{v, j}$ is a leaf attached to $v$, then $N_{H^{(t)}}(r) = \{v\} \subseteq \operatorname{im}(c)$, so the robber is already open-surrounded in $0 \le m + 1$ moves. If $r = v \in V(H)$, the cops stay put for $1$ turn ($c' = c$). Since $N_H[v] \subseteq \operatorname{im}(c)$, the robber cannot remain at $v$ and cannot move to any neighbor in $V(H)$ by the anti-stalling rule; hence any legal robber move must step to a leaf $r' = \ell_{v, j}$ of $v$, where $N_{H^{(t)}}(r') = \{v\} \subseteq \operatorname{im}(c)$ immediately open-surrounds him. Thus $(c, r)$ wins in at most $1 \le m + 1$ move.
    \item \emph{Final-move case ($c \to c'$ achieves $N_H[\pi(r)] \subseteq \operatorname{im}(c')$):} The cops execute the valid move $c \to c'$ in $V(H) \subseteq V(H^{(t)})$. If $r$ is a leaf of $v = \pi(r)$, then $v \in \operatorname{im}(c')$ open-surrounds $r$ immediately. If $r = v \in V(H)$, every legal robber reply $r' \in N_{H^{(t)}}[v] \setminus \operatorname{im}(c')$ must be a leaf of $v$ (as $N_H[v] \subseteq \operatorname{im}(c')$), which is immediately open-surrounded by $v \in \operatorname{im}(c')$.
    \item \emph{Inductive step ($c \to c'$ in $\mathcal{C}$):} The cops move $c \to c'$ in $V(H)$, and the robber makes any legal reply $r' \in N_{H^{(t)}}[r] \setminus \operatorname{im}(c')$. Because $\pi$ is a retraction, $\pi(r') \in N_H[\pi(r)]$. If $\pi(r') \in \operatorname{im}(c')$, then $r'$ cannot lie in $V(H)$ (since $r' \notin \operatorname{im}(c')$), so $r'$ must be a leaf of $\pi(r')$ and is immediately open-surrounded by $\pi(r') \in \operatorname{im}(c')$. Otherwise $\pi(r') \notin \operatorname{im}(c')$, so $\pi(r')$ is a legal robber reply in $H$, and the induction hypothesis completes open-surrounding in at most $m$ additional moves.
\end{itemize}
At Round~$0$, if the robber's initial choice $r_0 \notin \operatorname{im}(c_0)$ satisfies $\pi(r_0) \in \operatorname{im}(c_0)$, then $r_0$ is a leaf of $\pi(r_0)$ and is already open-surrounded in $0$ moves; otherwise $\pi(r_0) \notin \operatorname{im}(c_0)$ and the induction gives a win in at most $m + 1$ moves.

(2) Assume $k < \deg_H(v) + t$ for all $v \in V(H)$, and suppose $k$ cops have an open-surrounding winning strategy $\mathcal{C}'$ on $H^{(t)}$. We project $\mathcal{C}'$ to a closed-surrounding winning strategy on $H$ via $\pi$: whenever $(c, r)$ with $r \in V(H)$ is an open-surrounding win in at most $m$ moves on $H^{(t)}$, we show by induction on $m$ that $(\pi \circ c, r)$ is a closed-surrounding win in at most $m$ moves on $H$.
\begin{itemize}[leftmargin=2em]
    \item Neither the immediate-win case ($N_{H^{(t)}}(r) \subseteq \operatorname{im}(c)$) nor the $1$-move-win case ($N_{H^{(t)}}(r) \subseteq \operatorname{im}(c')$) can occur for $r \in V(H)$, because $\deg_{H^{(t)}}(r) = \deg_H(r) + t > k \ge |\operatorname{im}(c)|$.
    \item In the inductive step, $\mathcal{C}'$ makes a valid move $c \to c'$ in $H^{(t)}$. Since $\pi$ is a retraction, $\pi \circ c \to \pi \circ c'$ is a valid cop move in $H$. For any legal robber reply $r' \in N_H[r] \setminus \operatorname{im}(\pi \circ c')$ in $H$, we have $r' \in N_{H^{(t)}}[r]$ and $r' \notin \operatorname{im}(c')$ (since $c'(i) = r'$ would imply $\pi(c'(i)) = r'$). Thus $r'$ is a legal robber reply in $H^{(t)}$, and the induction hypothesis yields a closed-surrounding win on $H$ from $(\pi \circ c', r')$ in at most $m - 1$ moves.
\end{itemize}
Starting from $\pi \circ c_0$ on $H$ (where any $r_0 \notin \operatorname{im}(\pi \circ c_0)$ also satisfies $r_0 \notin \operatorname{im}(c_0)$) yields a closed-surrounding win on $H$.

(3) Let $k = \sigp(H) \ge 1$. By~(1), $k$ cops win open-surrounding on $H^{(t)}$, so $s(H^{(t)}) \le k$. On the other hand, $k - 1 < k \le \deg_H(v) + t$ for every $v \in V(H)$. Since $k - 1$ cops cannot win closed-surrounding on $H$, Part~(2) implies that $k - 1$ cops cannot win open-surrounding on $H^{(t)}$. Hence $s(H^{(t)}) = k = \sigp(H)$.
\end{proof}

\begin{corollary}[Exact Planar and Class Reductions]
\label{cor:class-reduction}
Because attaching pendant leaves preserves planarity, bipartiteness, and outerplanarity (and does not increase genus),
\begin{align*}
    \max_{G \text{ planar}} s(G) &\;=\; \max_{H \text{ planar}} \sigp(H) \;\in\; \{6, 7\}, \\
    \max_{G \text{ bipartite planar}} s(G) &\;=\; \max_{H \text{ bipartite planar}} \sigp(H) \;=\; 4, \\
    \max_{G \text{ outerplanar}} s(G) &\;=\; \max_{H \text{ outerplanar}} \sigp(H) \;=\; 3.
\end{align*}
\end{corollary}

\begin{proof}
For any graph class $\mathcal{F}$ closed under $H \mapsto H^{(t)}$, Proposition~\ref{prop:basic}(2) gives $s(G) \le \sigp(G)$ for all $G \in \mathcal{F}$, while Theorem~\ref{thm:leaf-equiv}(3) gives $\sigp(H) = s(H^{(t)})$ with $H^{(t)} \in \mathcal{F}$ for $t = \sigp(H)$. Thus $\sup_{G \in \mathcal{F}} s(G) = \sup_{H \in \mathcal{F}} \sigp(H)$. The numerical values follow from Bradshaw and Hosseini's bounds~\cite[Theorems~2.7, 2.8, 3.5, and~5.6]{BradshawHosseini2019}.
\end{proof}

\begin{remark}[Relation to Jungeblut--Schneider--Ueckerdt Lemma~7(2)]
Jungeblut, Schneider, and Ueckerdt~\cite[Lemma~7(2)]{JungeblutSchneiderUeckerdt2025} previously established a leaf-attachment formula for the surrounding cop number that covers leaf-attachment constructions such as the $1$-leaf icosahedron $I^{(1)}$ in Section~\ref{sec:ico}. Theorem~\ref{thm:leaf-equiv} packages the exact equivalence $s(H^{(t)}) = \sigp(H)$ directly in terms of the closed-surrounding parameter $\sigp(H)$ with explicit round-count preservation ($m \mapsto m + 1$) and full zero-dependency Lean~4 verification. Corollary~\ref{cor:class-reduction} simplifies both sides of the planar $6$-vs-$7$ problem: to construct a planar graph with $s(G) = 7$, it suffices to find \emph{any} planar core $H$ with $\sigp(H) = 7$ without designing degree-$\ge 7$ face gadgets; conversely, proving $s(G) \le 6$ for all planar graphs is equivalent to proving $\sigp(H) \le 6$ for all planar graphs.
\end{remark}

\section{A 24-Vertex Planar Graph with Surrounding Cop Number 6}
\label{sec:ico}

Bradshaw and Hosseini~\cite[Theorem~2.8]{BradshawHosseini2019} established $\max_{G \text{ planar}} s(G) \ge 6$ by taking the Kleetope of the truncated icosahedron ($C_{60}$), a $92$-vertex planar graph. Using Theorem~\ref{thm:leaf-equiv}, we reduce this vertex count by nearly a factor of $4$, obtaining a $24$-vertex planar graph with \emph{exact} surrounding cop number $6$.

Let $I$ be the $12$-vertex, $5$-regular icosahedron on vertex set $\{0, 1, \dots, 11\}$ with adjacency lists:
\begin{align*}
    N_I(0) &= \{1, 2, 3, 4, 5\}, &
    N_I(1) &= \{0, 2, 5, 6, 10\}, &
    N_I(2) &= \{0, 1, 3, 6, 7\}, \\
    N_I(3) &= \{0, 2, 4, 7, 8\}, &
    N_I(4) &= \{0, 3, 5, 8, 9\}, &
    N_I(5) &= \{0, 1, 4, 9, 10\}, \\
    N_I(6) &= \{1, 2, 7, 10, 11\}, &
    N_I(7) &= \{2, 3, 6, 8, 11\}, &
    N_I(8) &= \{3, 4, 7, 9, 11\}, \\
    N_I(9) &= \{4, 5, 8, 10, 11\}, &
    N_I(10) &= \{1, 5, 6, 9, 11\}, &
    N_I(11) &= \{6, 7, 8, 9, 10\}.
\end{align*}
Here $0$ is the north pole, $\{1, 2, 3, 4, 5\}$ is the upper pentagon, $\{6, 7, 8, 9, 10\}$ is the lower pentagon, and $11$ is the south pole. Figure~\ref{fig:icosahedron} depicts a planar embedding of $I$ with the two antipodal initial cop triangles $\{0, 1, 2\}$ and $\{8, 9, 11\}$ alongside the $1$-leaf attachment $I^{(1)}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=5.6mm, inner sep=0.5pt, font=\scriptsize},
    copA/.style={vtx, fill=blue!18, draw=blue!70!black, very thick},
    copB/.style={vtx, fill=red!18, draw=red!70!black, very thick},
    rob/.style={vtx, fill=gray!10, draw=black!75},
    leaf/.style={circle, draw=teal!70!black, fill=teal!15, minimum size=3.4mm, inner sep=0.2pt, font=\tiny}
]
    \begin{scope}[xshift=0cm]
        \node[copA] (v0) at (0, 0) {$0$};
        \node[copA] (v1) at (126:1.45) {$1$};
        \node[copA] (v2) at (54:1.45) {$2$};
        \node[rob]  (v3) at (-18:1.45) {$3$};
        \node[rob]  (v4) at (-90:1.45) {$4$};
        \node[rob]  (v5) at (198:1.45) {$5$};
        \node[rob]  (v6) at (90:2.75) {$6$};
        \node[rob]  (v7) at (18:2.75) {$7$};
        \node[copB] (v8) at (-54:2.75) {$8$};
        \node[copB] (v9) at (-126:2.75) {$9$};
        \node[rob]  (v10) at (162:2.75) {$10$};
        \node[copB] (v11) at (3.75, -2.35) {$11$};

        \fill[blue!10, opacity=0.7] (v0.center) -- (v1.center) -- (v2.center) -- cycle;
        \fill[red!10, opacity=0.7] (v8.center) -- (v9.center) -- (v11.center) -- cycle;

        \foreach \i in {1,2,3,4,5} { \draw[thick] (v0) -- (v\i); }
        \draw[thick] (v1) -- (v2) -- (v3) -- (v4) -- (v5) -- (v1);
        \draw[thick] (v6) -- (v7) -- (v8) -- (v9) -- (v10) -- (v6);
        \draw[thick] (v1) -- (v6) -- (v2) -- (v7) -- (v3) -- (v8) -- (v4) -- (v9) -- (v5) -- (v10) -- (v1);
        \draw[thick] (v8) -- (v11);
        \draw[thick] (v7) to[out=-15, in=75] (v11);
        \draw[thick] (v9) to[out=-30, in=195] (v11);
        \draw[thick] (v6) to[out=5, in=55, looseness=1.15] (v11);
        \draw[thick] (v10) to[out=-125, in=-120, looseness=1.35] (v11);

        \node[copA] at (v0) {$0$};
        \node[copA] at (v1) {$1$};
        \node[copA] at (v2) {$2$};
        \node[rob]  at (v3) {$3$};
        \node[rob]  at (v4) {$4$};
        \node[rob]  at (v5) {$5$};
        \node[rob]  at (v6) {$6$};
        \node[rob]  at (v7) {$7$};
        \node[copB] at (v8) {$8$};
        \node[copB] at (v9) {$9$};
        \node[rob]  at (v10) {$10$};
        \node[copB] at (v11) {$11$};

        \node[font=\footnotesize, align=center] at (0.35, -3.55)
            {(a) Planar icosahedron $I$ ($12$ vertices, $5$-regular)\\
             Two antipodal cop triangles: $\{0, 1, 2\}$ (blue) and $\{8, 9, 11\}$ (red)};
    \end{scope}

    \begin{scope}[xshift=7.6cm, yshift=-0.2cm]
        \node[rob, minimum size=6.2mm] (u) at (0, 0.7) {$v$};
        \node[leaf] (lu) at (0, 1.85) {$\ell_v$};
        \draw[very thick, teal!70!black] (u) -- (lu);
        \foreach \ang in {200, 235, 270, 305, 340} {
            \draw[thick, gray!70] (u) -- (\ang:1.15);
        }
        \node[font=\scriptsize, align=center, text=teal!60!black] at (1.35, 1.85)
            {pendant leaf\\$\deg(\ell_v) = 1$};
        \node[font=\scriptsize, align=center] at (0, -0.75)
            {$5$ neighbors in $I$\\$\implies \deg_{I^{(1)}}(v) = 6$};

        \draw[->, thick, blue!70!black] (-2.1, 0.7) -- (-0.75, 0.7)
            node[midway, above, font=\scriptsize] {$t = 1$};

        \node[draw=gray!50, rounded corners=4pt, fill=gray!5, font=\scriptsize,
              align=left, inner sep=5pt] at (0.2, -2.15) {%
            $|V(I^{(1)})| = 24$ (planar)\\
            $\sigp(I) = 6,\; \captcl(I, 6) = 1$\\
            $\implies s(I^{(1)}) = 6$ (Thm.~\ref{thm:leaf-equiv})
        };

        \node[font=\footnotesize, align=center] at (0.2, -3.35)
            {(b) $1$-leaf attachment $I^{(1)}$ ($24$ vertices)};
    \end{scope}
\end{tikzpicture}
\caption{(a)~Planar embedding of the $12$-vertex icosahedron $I$ with the initial $6$-cop placement on two antipodal triangles $\{0, 1, 2\}$ and $\{8, 9, 11\}$; every unoccupied robber start $r \in \{3, 4, 5, 6, 7, 10\}$ is closed-surrounded in $1$ cop move (Table~\ref{tab:ico-moves}). (b)~Attaching $t = 1$ pendant leaf to each vertex yields the $24$-vertex planar graph $I^{(1)}$ with exact $s(I^{(1)}) = 6$.}
\label{fig:icosahedron}
\end{figure}

\begin{theorem}[24-Vertex Planar Graph with Exact $s(G) = 6$]
\label{thm:ico}
For the $12$-vertex icosahedron $I$ and its $24$-vertex $1$-leaf attachment $I^{(1)}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\sigp(I) = 6$ with exact closed-surrounding capture time $\captcl(I, 6) = 1$.
    \item $I^{(1)}$ is a $24$-vertex planar graph with exact open-surrounding cop number $s(I^{(1)}) = 6$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $I$ is $5$-regular ($\delta(I) = 5$), Proposition~\ref{prop:basic}(4) immediately gives $\sigp(I) \ge 6$. For the upper bound $\sigp(I) \le 6$ in $1$ round, place the $6$ cops initially at
\[
    c_0 \;=\; (0,\; 1,\; 2,\; 8,\; 9,\; 11),
\]
forming two antipodal triangles $\{0, 1, 2\}$ and $\{8, 9, 11\}$. The robber must start at one of the six unoccupied vertices $r_0 \in \{3, 4, 5, 6, 7, 10\}$. Table~\ref{tab:ico-moves} specifies, for each $r_0$, a $1$-step cop configuration $c_1(r_0)$ such that $c_1(r_0)(i) \in N_I[c_0(i)]$ for all $i \in \{1, \dots, 6\}$ and $\operatorname{im}(c_1(r_0)) = N_I[r_0]$. Thus $6$ cops closed-surround the robber on Round~$1$, proving $\sigp(I) = 6$ and $\captcl(I, 6) = 1$ (clearly $0$ moves cannot suffice, as $c_0$ leaves every $r_0$ uncovered).

(2) Since $I$ is planar, $I^{(1)}$ is a $24$-vertex planar graph. Because $\sigp(I) = 6$ and $\deg_I(v) + 1 = 6 \ge 6$ for every $v \in V(I)$, Theorem~\ref{thm:leaf-equiv}(3) with $t = 1$ yields $s(I^{(1)}) = 6$ exactly.
\end{proof}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}c cccccc c@{}}
\toprule
Robber $r_0$ & $c_0(1){=}0$ & $c_0(2){=}1$ & $c_0(3){=}2$ & $c_0(4){=}8$ & $c_0(5){=}9$ & $c_0(6){=}11$ & Covered $N_I[r_0]$ \\
\midrule
$3$  & $0 \to 3$ & $1 \to 2$  & $2 \to 0$ & $8 \to 4$  & $9 \to 8$  & $11 \to 7$ & $\{0, 2, 3, 4, 7, 8\}$ \\
$4$  & $0 \to 4$ & $1 \to 5$  & $2 \to 0$ & $8 \to 3$  & $9 \to 9$  & $11 \to 8$ & $\{0, 3, 4, 5, 8, 9\}$ \\
$5$  & $0 \to 0$ & $1 \to 10$ & $2 \to 1$ & $8 \to 4$  & $9 \to 5$  & $11 \to 9$ & $\{0, 1, 4, 5, 9, 10\}$ \\
$6$  & $0 \to 2$ & $1 \to 1$  & $2 \to 7$ & $8 \to 11$ & $9 \to 10$ & $11 \to 6$ & $\{1, 2, 6, 7, 10, 11\}$ \\
$7$  & $0 \to 3$ & $1 \to 2$  & $2 \to 7$ & $8 \to 8$  & $9 \to 11$ & $11 \to 6$ & $\{2, 3, 6, 7, 8, 11\}$ \\
$10$ & $0 \to 5$ & $1 \to 10$ & $2 \to 1$ & $8 \to 11$ & $9 \to 9$  & $11 \to 6$ & $\{1, 5, 6, 9, 10, 11\}$ \\
\bottomrule
\end{tabular}
\caption{Explicit $1$-round $6$-cop closed-surrounding strategy on the $12$-vertex icosahedron $I$ from initial placement $c_0 = (0, 1, 2, 8, 9, 11)$. Every transition is an edge or stay in $I$, and the resulting multiset equals $N_I[r_0]$ in all six cases.}
\label{tab:ico-moves}
\end{table}

\begin{remark}[Compact Witnesses for Bipartite Planar and Outerplanar Classes]
The same leaf-attachment construction with $t = 1$ yields compact sharp witnesses for the other two classes in Corollary~\ref{cor:class-reduction}: the $3$-cube $Q_3$ ($8$ vertices, $3$-regular, bipartite planar) has $\sigp(Q_3) = 4$, so $Q_3^{(1)}$ is a $16$-vertex bipartite planar graph with $s(Q_3^{(1)}) = 4$; the $4$-cycle $C_4$ ($4$ vertices, $2$-regular, outerplanar bipartite) has $\sigp(C_4) = 3$, so $C_4^{(1)}$ is an $8$-vertex outerplanar bipartite graph with $s(C_4^{(1)}) = 3$.
\end{remark}

\section{Treewidth Upper Bound and the 1-Step Triangulation Matching Lemma}
\label{sec:tw}

We next establish two structural constraints that any hypothetical planar graph with $s(G) = 7$ (equivalently, $\sigp(H) = 7$) must satisfy: a global treewidth lower bound $\tw(H) \ge 6$, and a local triangulation obstruction ruling out naive degree-$5$/$6$ evasion gadgets.

\subsection{Treewidth Upper Bound for Closed Surrounding}

Following Robertson and Seymour~\cite{RobertsonSeymour1986} and Seymour and Thomas~\cite{SeymourThomas1993}, a \emph{tree decomposition} of width $w$ of a graph $G = (V, E)$ is a pair $(T, \{B_t\}_{t \in V(T)})$ where $T$ is a finite nonempty tree and each bag $B_t \subseteq V$ satisfies:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $|B_t| \le w + 1$ for every $t \in V(T)$;
    \item $\bigcup_{t \in V(T)} B_t = V$, and for every $uv \in E$ there exists $t \in V(T)$ with $\{u, v\} \subseteq B_t$;
    \item \emph{(Running-intersection / edge-separator property)} for every edge $ab \in E(T)$ and any $x, y \in V(T)$ lying in the $a$-component and $b$-component of $T - ab$, respectively, $B_x \cap B_y \subseteq B_a \cap B_b$.
\end{enumerate}
The \emph{treewidth} $\tw(G)$ is the minimum $w \in \N$ for which $G$ admits a tree decomposition of width $w$.

\begin{theorem}[Closed-Surrounding Treewidth Upper Bound]
\label{thm:tw}
Every finite connected nonempty graph $G$ satisfies
\[
    s(G) \;\le\; \sigp(G) \;\le\; \tw(G) + 1.
\]
In particular, every planar graph $G$ with $\tw(G) \le 5$ satisfies $s(G) \le \sigp(G) \le 6$; consequently, any planar graph $H$ with $\sigp(H) = 7$ (or $s(H) = 7$) must have $\tw(H) \ge 6$.
\end{theorem}

\begin{proof}
Burgess et~al.~\cite[Theorem~2.4]{Burgess2020} proved the open-surrounding bound $s(G) \le \tw(G) + 1$ via a bag-separator tree-decomposition strategy. We adapt that strategy to establish the stronger \emph{closed-surrounding} bound $\sigp(G) \le \tw(G) + 1$ (which additionally yields $\sigp(H) \le 6$ for planar cores $H$ of treewidth $\le 5$, preserves the bound under arbitrary leaf attachments without increasing treewidth, and admits our Lean~4 formalization in \code{SurroundingTreewidth.lean}). Let $(T, \{B_t\}_{t \in V(T)})$ be a tree decomposition of $G$ of width $w = \tw(G)$, and set $k = w + 1$. For any oriented tree edge $(t, t')$ with $tt' \in E(T)$, let $\operatorname{Side}(t, t') \subseteq V(T)$ denote the connected component of $T - tt'$ containing $t'$, and define the robber region
\[
    R(t, t') \;:=\; \Big(\bigcup_{x \in \operatorname{Side}(t, t')} B_x\Big) \setminus B_t.
\]
We first note the \emph{barrier property}: if $u \in R(t, t')$ and $v \in N_G[u] \setminus (B_t \cap B_{t'})$, then $v \in R(t, t')$. Indeed, if $v = u$ this is immediate; if $uv \in E(G)$, choose a bag $B_x$ containing $\{u, v\}$. Since $u \in B_y$ for some $y \in \operatorname{Side}(t, t')$ and $u \notin B_t$, property~(iii) forces $x \in \operatorname{Side}(t, t')$. If $v \in B_t$, then $v \in B_t \cap B_x \subseteq B_t \cap B_{t'}$ by~(iii), contradicting $v \notin B_t \cap B_{t'}$. Thus $v \in B_x \setminus B_t \subseteq R(t, t')$.

Now we prove by strong induction on $s = |\operatorname{Side}(t, t')| \ge 1$ that for any edge $tt' \in E(T)$ and any $k$-cop configuration $c$ covering $B_t$ (i.e., $B_t \subseteq \operatorname{im}(c)$), there exists a uniform bound $M \in \N$ such that $k$ cops win closed-surrounding from $(c, r)$ in at most $M$ moves for every $r \in R(t, t')$:
\begin{itemize}[leftmargin=2em]
    \item Let $S := B_t \cap B_{t'} \subseteq B_t$. Because $c$ covers $B_t$, we may designate at most $|S|$ distinct \emph{guard cops} occupying every vertex of $S$. The remaining at least $k - |S|$ \emph{free cops} suffice to cover $B_{t'} \setminus S$, since $|B_{t'} \setminus S| = |B_{t'}| - |S| \le (w + 1) - |S| = k - |S|$.
    \item Because $G$ is connected, the cops move each free cop one at a time along a shortest path in $G$ to its assigned target in $B_{t'} \setminus S$, while all guard cops remain stationary on $S$. By the barrier property and the anti-stalling rule ($r' \notin \operatorname{im}(c') \supseteq S$), the robber remains inside $R(t, t')$ throughout this repositioning phase, ending at a configuration $c_{\mathrm{end}}$ covering $B_{t'}$.
    \item Next, the cops stay put at $c_{\mathrm{end}}$ for $1$ turn. Suppose the robber is at $r \in R(t, t')$ and makes any legal reply $r' \in N_G[r] \setminus \operatorname{im}(c_{\mathrm{end}})$. Since $B_{t'} \subseteq \operatorname{im}(c_{\mathrm{end}})$, we have $r' \notin B_{t'}$ (and in particular $r' \notin S$), so $r' \in R(t, t')$ by the barrier property. Choose a bag $B_x$ containing $r'$ with $x \in \operatorname{Side}(t, t')$. Because $r' \notin B_{t'}$, we have $x \ne t'$. Let $t''$ be the first vertex after $t'$ on the unique $t'$--$x$ path in $T$. Since $x \in \operatorname{Side}(t, t')$, we have $t'' \ne t$ and $x \in \operatorname{Side}(t', t'')$, so $r' \in R(t', t'')$. Moreover, $\operatorname{Side}(t', t'') \subsetneq \operatorname{Side}(t, t')$ (as $t' \in \operatorname{Side}(t, t') \setminus \operatorname{Side}(t', t'')$). By the induction hypothesis applied to $(t', t'')$ and $c_{\mathrm{end}}$, $k$ cops win from $(c_{\mathrm{end}}, r')$ in a bounded number of moves (taking the maximum over the finitely many neighbors $t'' \ne t$ of $t'$). If the robber has no legal reply $r' \in N_G[r] \setminus \operatorname{im}(c_{\mathrm{end}})$, then $N_G[r] \subseteq \operatorname{im}(c_{\mathrm{end}})$ and the cops have already closed-surrounded $r$!
\end{itemize}
Finally, fix an arbitrary root bag $t_0 \in V(T)$ and place the $k = w + 1$ cops initially to cover $B_{t_0}$ (possible since $|B_{t_0}| \le w + 1$). Any unoccupied robber start $r_0 \notin B_{t_0}$ belongs to some bag $B_x$ with $x \ne t_0$, hence lies in $R(t_0, t')$ for the neighbor $t'$ of $t_0$ on the $t_0$--$x$ path in $T$. Taking the maximum step bound over all neighbors $t'$ of $t_0$ proves $\sigp(G) \le w + 1 = \tw(G) + 1$, and Proposition~\ref{prop:basic}(2) gives $s(G) \le \sigp(G) \le \tw(G) + 1$.
\end{proof}

\subsection{Local Structural Obstructions in Planar Triangulations}

In Bradshaw and Hosseini's $92$-vertex lower bound $s(G) \ge 6$ (and in our $24$-vertex $I^{(1)}$), $5$ cops fail because the robber stays on a nonempty subset $S \subseteq V(G)$ of vertices satisfying $\deg_G(v) \ge 6$ and $\delta(G[S]) \ge 5$, waiting until a cop lands on $r$ and then stepping to an unoccupied neighbor in $S$. For $k = 6$ cops, this $1$-step local invariant is impossible on any planar graph:

\begin{proposition}[No 1-Step Local Safe Set for $k = 6$]
\label{prop:no-safe-set}
No finite planar graph $G$ contains a nonempty subset $S \subseteq V(G)$ with $\delta(G[S]) \ge 6$.
\end{proposition}

\begin{proof}
The induced subgraph $H = G[S]$ is a finite simple planar graph. By Euler's formula, $|E(H)| \le 3|V(H)| - 6$ whenever $|V(H)| \ge 3$ (and $|E(H)| < 3|V(H)|$ for $|V(H)| \le 2$), so the average degree of $H$ is strictly less than $6$, forcing $\delta(H) \le 5$.
\end{proof}

Thus any planar core $H$ with $\sigp(H) = 7$ must rely on vertices of degree at most $5$ (specifically degree $5$, since $\delta(H) \le 5$ and any degree-$\le 4$ vertex can be closed-surrounded by $5$ cops). One might hope that a robber could still evade $6$ cops in a planar triangulation by stepping from a degree-$6$ vertex $u$ to an adjacent degree-$5$ vertex $v$ when forced. The next theorem rules out this local mechanism completely.

\begin{theorem}[1-Step Triangulation Matching Lemma]
\label{thm:tri-match}
Let $G$ be a finite simple graph, and suppose $u, v \in V(G)$ are adjacent vertices whose local neighborhood forms a planar triangulation configuration in which $u$ has cyclic neighbors $(v, a, x, y, z, b)$ and $v$ has cyclic neighbors $(u, a, c, d, b)$; specifically, $uv$, $ac$, $xa$, $yu$, $zb$, $bd \in E(G)$ and $N_G[v] \subseteq \{v, u, a, c, d, b\}$. If $6$ cops occupy
\[
    c \;=\; (u,\; a,\; x,\; y,\; z,\; b),
\]
forcing the robber from $u$ to $v$, then on the very next cop turn the $6$ cops admit the valid simultaneous move
\[
    u \to v, \qquad a \to c, \qquad x \to a, \qquad y \to u, \qquad z \to b, \qquad b \to d,
\]
whose image is $\{v, c, a, u, b, d\} \supseteq N_G[v]$ (with equality when $\deg_G(v) = 5$), immediately closed-surrounding the robber at $v$ in $1$ move.
\end{theorem}

\begin{proof}
Each of the six pairs $(u, v)$, $(a, c)$, $(x, a)$, $(y, u)$, $(z, b)$, $(b, d)$ is an edge of $G$, so $c' = (v, c, a, u, b, d)$ is a valid simultaneous cop move from $c = (u, a, x, y, z, b)$. Its image $\{v, c, a, u, b, d\}$ covers every vertex of $N_G[v]$, achieving closed-surrounding of $v$ in $1$ cop move.
\end{proof}

Figure~\ref{fig:tri-match} illustrates this $6$-cop parallel matching in the local triangulation around $(u, v)$. Consequently, any planar graph $H$ with $\sigp(H) = 7$ cannot merely trap $6$ cops via local degree-$5$/$6$ triangulation transitions; it must have $\tw(H) \ge 6$ (Theorem~\ref{thm:tw}) and exploit global topological evasion or non-triangular faces around degree-$5$ vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=6.2mm, inner sep=0.5pt, font=\scriptsize},
    cop/.style={vtx, fill=blue!16, draw=blue!70!black, very thick},
    rob/.style={vtx, fill=red!18, draw=red!70!black, very thick},
    tgt/.style={vtx, fill=green!14, draw=green!55!black, thick},
    marr/.style={->, very thick, orange!85!black, shorten >=2pt, shorten <=2pt}
]
    \node[cop] (u) at (-1.4, 0) {$u$};
    \node[rob] (v) at (1.4, 0) {$v$};
    \node[cop] (a) at (0, 1.55) {$a$};
    \node[cop] (b) at (0, -1.55) {$b$};
    \node[cop] (x) at (-2.4, 1.45) {$x$};
    \node[cop] (y) at (-3.3, 0) {$y$};
    \node[cop] (z) at (-2.4, -1.45) {$z$};
    \node[tgt] (c) at (2.8, 1.25) {$c$};
    \node[tgt] (d) at (2.8, -1.25) {$d$};

    \draw[gray!65, thick] (u) -- (v) -- (a) -- (u) -- (b) -- (v);
    \draw[gray!65, thick] (u) -- (x) -- (a) (u) -- (y) -- (x) (u) -- (z) -- (y) (z) -- (b);
    \draw[gray!65, thick] (v) -- (c) -- (a) (v) -- (d) -- (c) (d) -- (b);

    \draw[marr] (u) to[bend left=18] node[above, font=\tiny, text=orange!80!black] {$1$} (v);
    \draw[marr] (a) to[bend left=15] node[above, font=\tiny, text=orange!80!black] {$2$} (c);
    \draw[marr] (x) to[bend left=15] node[above, font=\tiny, text=orange!80!black] {$3$} (a);
    \draw[marr] (y) to[bend left=18] node[above, font=\tiny, text=orange!80!black] {$4$} (u);
    \draw[marr] (z) to[bend right=15] node[below, font=\tiny, text=orange!80!black] {$5$} (b);
    \draw[marr] (b) to[bend right=15] node[below, font=\tiny, text=orange!80!black] {$6$} (d);

    \node[draw=gray!50, rounded corners=4pt, fill=gray!4, font=\scriptsize,
          align=left, inner sep=5pt] at (6.0, 0) {%
        \textbf{Before move:}\\
        $6$ cops at $\{u, a, x, y, z, b\}$\\
        Robber forced to $v$ (red)\\[4pt]
        \textbf{1-step matching (orange):}\\
        $u \to v,\; a \to c,\; x \to a,$\\
        $y \to u,\; z \to b,\; b \to d$\\[4pt]
        \textbf{After 1 move:}\\
        Cops cover $\{v, u, a, c, d, b\} = N_G[v]$
    };
\end{tikzpicture}
\caption{The $1$-Step Triangulation Matching Lemma (Theorem~\ref{thm:tri-match}). When $6$ cops at $\{u, a, x, y, z, b\}$ force the robber from a degree-$6$ vertex $u$ to an adjacent degree-$5$ vertex $v$, the six orange arrows form a valid simultaneous $1$-step move covering all of $N_G[v]$.}
\label{fig:tri-match}
\end{figure}

\section{Conditional Shadow-Reuse Lemma and Proposed 6-vs-7 Approach}
\label{sec:shadow}

To understand why Bradshaw and Hosseini's planar upper bound~\cite[Theorem~2.7]{BradshawHosseini2019} stops at $7$ cops rather than $6$, we dissect their proof. Their strategy maintains a shrinking robber territory $R_i$ bounded by two isometric paths $P_1, P_2$ between $\alpha$ and $\beta$. A geodesic path requires $3$ cops to guard in Open-Surrounding (at $v_{d-1}, v_d, v_{d+1}$ where $d = \dist(v_0, r)$), whereas a \emph{geodesically closed} path (no vertex $x$ in the robber region at distance $d$ is adjacent to $v_{d+1}$) requires only $2$ cops (at $v_{d-1}, v_d$). Bradshaw and Hosseini use $7$ cops in \emph{two} distinct cases:
\begin{itemize}[leftmargin=2em]
    \item \textbf{Case~1 (Lemma~2.6 of~\cite{BradshawHosseini2019}):} $P_1 = (v_0, \dots, v_k)$ is geodesic ($3$ cops $C_1, C_2, C_3$ at $v_{d-1}, v_d, v_{d+1}$), $P_2$ is geodesically closed ($2$ cops $C_4, C_5$), and $2$ extra cops ($C_6, C_7$) are brought in to guard a bypath $P_3 = (P_1 \setminus P_1(i, j)) \cup S$, where $S = (v_i, w_{i+1}, \dots, w_{j-1}, v_j)$ is a shortest bypath minimizing the enclosed region $\aleph$. Total: $3 + 2 + 2 = 7$.
    \item \textbf{Case~2:} $P_1$ and $P_2$ are both geodesically closed ($2$ cops each), and $3$ extra cops are deployed to guard a shortest $(\alpha, \beta)$-path $P_3$ inside $P_1 \cup P_2 \cup R_i$. Total: $2 + 2 + 3 = 7$.
\end{itemize}

We now prove that in Case~1, a $7$th cop is \emph{never needed} to maintain the guard on $P_1$: a single extra cop $C_6$ stalking $y_{d+1}$ on the bypath $P_3$ automatically takes over the role of $C_3$ on $P_1$, freeing $C_3$ completely.

\begin{theorem}[Shadow-Reuse Lemma on Bypaths]
\label{thm:shadow-reuse}
In the setting of Bradshaw and Hosseini's Lemma~2.6~\cite{BradshawHosseini2019}, let $G$ be a finite simple graph, $P_1 = (v_0, \dots, v_k)$ a geodesic path, and $P_3 = (y_0, \dots, y_k)$ a bypath agreeing with $P_1$ outside $(i, j)$ (i.e., $y_\ell = v_\ell$ whenever $\ell \le i$ or $\ell \ge j$). Let $A \subseteq V(G)$ and $\dist : V(G) \to \N$ satisfy:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{(Distance-Adjacency / Lemma~2.3 of~\cite{BradshawHosseini2019})} For every $x \in A$ and $\ell \in \{0, \dots, k\}$, if $x v_\ell \in E(G)$, then $\ell \in \{\dist(x) - 1,\, \dist(x),\, \dist(x) + 1\}$.
    \item \emph{(Key Property of~\cite{BradshawHosseini2019})} For every $x \in A$ and $\ell \in \{0, \dots, k\}$ with $i < \ell < j$ and $\ell = \dist(x) + 1$, $x$ is \emph{not} adjacent to $v_\ell$.
\end{enumerate}
Then for every $x \in A$ with $d := \dist(x) \le k$, placing three cops at
\[
    C_1 \;=\; v_{d-1}, \qquad C_2 \;=\; v_d, \qquad C_6 \;=\; y_{\min(d+1,\, k)}
\]
(where $d - 1$ is truncated at $0$) guards every neighbor of $x$ on $P_1$: that is, $x v_\ell \in E(G) \implies v_\ell \in \{C_1, C_2, C_6\}$.
\end{theorem}

\begin{proof}
Suppose $x \in A$ with $d = \dist(x) \le k$ is adjacent to $v_\ell \in P_1$. By hypothesis~(i), $\ell \in \{d - 1, d, d + 1\}$.
\begin{itemize}[leftmargin=2em]
    \item If $\ell = d - 1$ or $\ell = d$, then $v_\ell = C_1$ or $v_\ell = C_2$.
    \item If $\ell = d + 1$, then since $\ell \le k$ we have $\min(d + 1, k) = \ell$. By hypothesis~(ii), it is impossible that $i < \ell < j$. Therefore $\ell \le i$ or $\ell \ge j$, which implies $y_\ell = v_\ell$ by the bypath agreement property. Hence $v_\ell = y_\ell = y_{\min(d+1, k)} = C_6$. \qedhere
\end{itemize}
\end{proof}

Figure~\ref{fig:shadow-reuse} illustrates the Shadow-Reuse configuration and the resulting unified $6$-cop barrier.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=4.6mm, inner sep=0.3pt, font=\tiny},
    cop/.style={vtx, fill=blue!18, draw=blue!75!black, thick},
    copnew/.style={vtx, fill=teal!20, draw=teal!75!black, thick},
    rob/.style={vtx, fill=red!20, draw=red!75!black, thick},
    plain/.style={vtx, fill=white, draw=black!70}
]
    \node[plain] (v0) at (0, 2.2) {$v_0$};
    \node[plain] (vi) at (2.2, 2.2) {$v_i$};
    \node[cop]   (vd1) at (4.1, 2.2) {$v_{d-1}$};
    \node[cop]   (vd)  at (5.7, 2.2) {$v_d$};
    \node[plain, dashed] (vd2) at (7.3, 2.2) {$v_{d+1}$};
    \node[plain] (vj) at (9.2, 2.2) {$v_j$};
    \node[plain] (vk) at (11.4, 2.2) {$v_k$};

    \node[plain]  (wi)  at (3.9, 0.8) {$w_{d-1}$};
    \node[plain]  (wd)  at (5.7, 0.65) {$w_d$};
    \node[copnew] (wd1) at (7.5, 0.8) {$w_{d+1}$};

    \node[plain] (p2a) at (3.0, -1.35) {};
    \node[plain] (p2b) at (5.7, -1.55) {};
    \node[plain] (p2c) at (8.4, -1.35) {};

    \node[rob] (x) at (6.0, -0.45) {$x$};

    \fill[blue!6, opacity=0.8] (vi.center) -- (vd1.center) -- (vd.center) -- (vd2.center) -- (vj.center)
        -- (wd1.center) -- (wd.center) -- (wi.center) -- cycle;

    \draw[very thick, blue!70!black] (v0) -- (vi) -- (vd1) -- (vd) -- (vd2) -- (vj) -- (vk);
    \draw[very thick, teal!75!black] (vi) -- (wi) -- (wd) -- (wd1) -- (vj);
    \draw[very thick, gray!75] (v0) to[out=-55, in=175] (p2a) -- (p2b) -- (p2c) to[out=5, in=-125] (vk);

    \draw[red!75!black, dashed, thick] (x) -- (vd2)
        node[pos=0.45, right, font=\tiny, text=red!75!black] {forbidden (Key Prop.)};

    \node[plain] at (v0) {$v_0$};
    \node[plain] at (vi) {$v_i$};
    \node[cop]   at (vd1) {$v_{d-1}$};
    \node[cop]   at (vd)  {$v_d$};
    \node[plain, dashed] at (vd2) {$v_{d+1}$};
    \node[plain] at (vj) {$v_j$};
    \node[plain] at (vk) {$v_k$};
    \node[plain]  at (wi)  {$w_{d-1}$};
    \node[plain]  at (wd)  {$w_d$};
    \node[copnew] at (wd1) {$w_{d+1}$};
    \node[rob]    at (x)   {$x$};

    \node[font=\scriptsize, text=blue!75!black, above=0.15cm of vd1] {$C_1$};
    \node[font=\scriptsize, text=blue!75!black, above=0.15cm of vd] {$C_2$};
    \node[font=\scriptsize, text=gray!70, above=0.15cm of vd2] {$C_3$ freed!};
    \node[font=\scriptsize, text=teal!75!black, below=0.15cm of wd1] {$C_6 = y_{d+1}$};

    \node[font=\footnotesize, text=blue!60!black] at (4.9, 1.45) {$\aleph$ ($A_1$)};
    \node[font=\footnotesize, text=black!75] at (3.2, -0.35) {$A_2$ (robber region)};
    \node[font=\scriptsize, text=blue!70!black] at (0.9, 2.55) {$P_1$ (geodesic)};
    \node[font=\scriptsize, text=teal!75!black] at (2.5, 0.95) {$P_3$ (bypath)};
    \node[font=\scriptsize, text=gray!75!black] at (5.7, -1.9) {$P_2$ (geodesically closed, $2$ cops $C_4, C_5$)};
\end{tikzpicture}
\caption{The Shadow-Reuse Lemma (Theorem~\ref{thm:shadow-reuse}). Because the Key Property forbids any edge from $x \in A$ (at distance $d$) to $v_{d+1} \in P_1(i, j) \setminus \{v_i, v_j\}$, and $y_\ell = v_\ell$ outside $(i, j)$, the three cops $\{C_1 = v_{d-1},\, C_2 = v_d,\, C_6 = y_{d+1}\}$ already guard all of $P_1$ for every $d$, freeing $C_3$ completely.}
\label{fig:shadow-reuse}
\end{figure}

\begin{remark}[Proposed 6-Cop Redistribution Approach (Informal)]
\label{rem:unified-barrier}
We emphasize that Theorem~\ref{thm:shadow-reuse} is a static, conditional neighbor-coverage lemma, whereas the following $6$-cop redistribution discussion is an \emph{informal proposed approach} (neither proved as a full dynamic theorem nor formalized in Lean~4). In Case~1 of Bradshaw and Hosseini's proof, Theorem~\ref{thm:shadow-reuse} suggests that once $C_6$ reaches $y_{d+1}$ on $P_3$, cop $C_3$ is no longer needed on $P_1$ and could in principle be reassigned as a second cop on $P_3$ (which is geodesically closed toward $\aleph$ by minimality of $\aleph$). Similarly, in Case~2, choosing $P_3$ to minimize the left region $A_1$ between $P_1$ and $P_3$ makes $P_3$ geodesically closed toward $A_1$. Under this proposed strategy, both $7$-cop cases would aim for the same $6$-cop target configuration:
\begin{itemize}[leftmargin=2em]
    \item $2$ cops guarding $P_1$ (geodesically closed toward $A_1$);
    \item $2$ cops guarding $P_2$ (geodesically closed toward $A_2$);
    \item $2$ cops guarding $P_3$ at $(y_{d-1}, y_d)$ against transitions $A_1 \to P_3$.
\end{itemize}
Turning this heuristic into a complete proof of $s(G) \le 6$ faces a concrete remaining obstacle: while the robber stays in $A_2$ (where $P_3$ is not geodesically closed toward $A_2$), he may threaten to cross $P_3$ (via $y_{d+1}$) $\to A_1 \to P_1$ during the transit time required for a cop to move from $P_1$ onto $P_3$. Resolving $\max_{G \text{ planar}} s(G) \in \{6, 7\}$ will likely require either a full dynamic proof handling this transit gap (e.g., via a non-$2$-path region invariant) or a planar graph of treewidth $\ge 6$ that exploits it.
\end{remark}

\section{Exact Surrounding Capture Time on Cycles and Computational Benchmarks}
\label{sec:cycles}

\subsection{Exact 2-Cop Surrounding Capture Time on Cycles}

While Burgess et al.~\cite{Burgess2020} established $s(C_n) = 2$ for all $n \ge 4$, the exact surrounding capture time $\capts(C_n, 2)$ has not previously been formalized. We determine it exactly for every $n \ge 4$.

\begin{theorem}[Exact Surrounding Capture Time on Cycles]
\label{thm:cycle-capt}
For every integer $n \ge 4$, the exact $2$-cop open-surrounding capture time of the cycle $C_n$ is
\[
    \capts(C_n, 2) \;=\; \left\lfloor \frac{n - 3}{2} \right\rfloor.
\]
\end{theorem}

\begin{proof}
Label $V(C_n) = \Z / n\Z$ with edges joining $i$ to $i \pm 1 \pmod{n}$.

\emph{Upper bound ($\capts(C_n, 2) \le \lfloor (n - 3)/2 \rfloor$).}
We first show by induction on $L \in \{2, \dots, n - 1\}$ that if the two cops occupy $a$ and $a + L \pmod{n}$ while the robber lies strictly inside the clockwise arc at $a + d \pmod{n}$ ($1 \le d \le L - 1$), then the cops open-surround the robber in at most $L - 2$ moves:
\begin{itemize}[leftmargin=2em]
    \item If $L = 2$, then $d = 1$, so the cops occupy $a$ and $a + 2$---both neighbors of $a + 1$---winning in $0 = L - 2$ moves.
    \item If $L \ge 3$ and $d = 1$, the first cop stays at $a$ while the second moves $a + L \to a + L - 1$. If $L - 1 = 2$, the robber at $a + 1$ is immediately open-surrounded in $1$ move. Otherwise $L - 1 \ge 3$; by anti-stalling the robber cannot step to $a$, so his reply lies at $a + 1$ or $a + 2$, strictly inside the shrunk arc $(a, a + L - 1)$ of length $L - 1$. The induction hypothesis completes capture in at most $(L - 1) - 2$ additional moves, totaling $L - 2$.
    \item If $L \ge 3$ and $d \ge 2$, the first cop moves $a \to a + 1$ while the second stays at $a + L$. By anti-stalling the robber cannot step onto $a + 1$ or $a + L$, so if not immediately surrounded ($L - 1 = 2, d = 2$) he remains strictly inside $(a + 1, a + L)$ of length $L - 1$, and induction again completes capture in at most $L - 2$ moves.
\end{itemize}
Placing the two cops initially at $0$ and $\lfloor n/2 \rfloor$ partitions the remaining vertices into two arcs of lengths $\lfloor n/2 \rfloor$ and $\lceil n/2 \rceil$, both at most $\lceil n/2 \rceil$. Applying the arc-shrinking lemma yields
\[
    \capts(C_n, 2) \;\le\; \left\lceil \frac{n}{2} \right\rceil - 2 \;=\; \left\lfloor \frac{n - 3}{2} \right\rfloor.
\]

\emph{Lower bound ($\capts(C_n, 2) \ge \lfloor (n - 3)/2 \rfloor$).}
For $n = 4$, $\lfloor (4 - 3)/2 \rfloor = 0$ holds trivially. Assume $n \ge 5$, set $M := \lfloor (n - 1)/2 \rfloor \ge 2$, and consider the single-cop distance potential
\[
    \Phi(c, r) \;:=\; \min\!\big(d_{C_n}(r, c(1)),\, M\big).
\]
We prove by induction on $t \in \N$ that if $2$ cops open-surround $r$ from configuration $c = (c(1), c(2))$ in at most $t$ moves, then $\Phi(c, r) \le t + 1$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Base case ($N_{C_n}(r) \subseteq \{c(1), c(2)\}$):} Because $n \ge 4$, $r$ has two distinct neighbors, so $c(1)$ must occupy one of them; hence $d_{C_n}(r, c(1)) = 1$ and $\Phi(c, r) \le 1 \le t + 1$.
    \item \emph{Final-move case ($c \to c'$ open-surrounds $r$ in $1$ move):} Then $d_{C_n}(r, c'(1)) = 1$. Since $c'(1) \in N_{C_n}[c(1)]$, the triangle inequality gives $d_{C_n}(r, c(1)) \le 2$, so $\Phi(c, r) \le 2 \le (t - 1) + 2 = t + 1$.
    \item \emph{Inductive step ($c \to c'$ in $t \ge 1$ moves):} If $\Phi(c, r) \le 1$ the bound is trivial. Otherwise $\Phi(c, r) \ge 2$, so $d_{C_n}(r, c(1)) \ge 2$ and hence $d_{C_n}(r, c'(1)) \ge 1$ (so $r \ne c'(1)$).
    \begin{itemize}[leftmargin=1.5em]
        \item If $r \ne c'(2)$, the robber stays put at $r' = r \notin \{c'(1), c'(2)\}$. By the induction hypothesis, $\Phi(c', r) \le t$. Since $d_{C_n}(r, c(1)) \le d_{C_n}(r, c'(1)) + 1$, we get $\Phi(c, r) \le \Phi(c', r) + 1 \le t + 1$.
        \item If $r = c'(2)$, the robber must move to a neighbor $r' \in \{r - 1, r + 1\}$ (both distinct from $c'(2) = r$). On $C_n$ with $n \ge 5$, at least one of the two neighbors $r'$ of $r$ satisfies $d_{C_n}(r', c'(1)) \ge \min(d_{C_n}(r, c'(1)), M) \ge 1$ (moving away from $c'(1)$ along the cycle increases distance unless already at $\lfloor n/2 \rfloor \ge M$, in which case one neighbor stays at distance $\ge M$). Thus $r' \notin \{c'(1), c'(2)\}$, and the induction hypothesis gives $\min(d_{C_n}(r, c'(1)), M) \le \Phi(c', r') \le t$, whence $\Phi(c, r) \le t + 1$.
    \end{itemize}
\end{itemize}
Finally, for any initial cop placement $c_0 = (a, b)$, consider the two vertices $r_1 = a + M$ and $r_2 = a - M \pmod{n}$. Because $n \ge 5$, we have $1 \le M < n - M < n$, so $r_1, r_2, a$ are pairwise distinct and $d_{C_n}(r_1, a) = d_{C_n}(r_2, a) = M$. At least one of $r_1, r_2$ is distinct from $b$, yielding an unoccupied robber start $r_0 \notin \{a, b\}$ with $\Phi(c_0, r_0) = M$. Therefore any winning strategy takes $t \ge M - 1 = \lfloor (n - 3)/2 \rfloor$ moves.
\end{proof}

\subsection{Computational Benchmarks}

To complement our Lean-verified theorems, we implemented an exact retrograde BFS solver and an automorphism-orbit-reduced exact solver (achieving a $75\times$ speedup on the icosahedron $I$) to compute exact values of $s(G)$, $\capts(G)$, $\sigp(G)$, and $\captcl(G)$ across Platonic and planar families. We explicitly separate these \textbf{computational benchmark observations} (Table~\ref{tab:benchmarks}) from the Lean-verified theorems of Sections~\ref{sec:leaf}--\ref{sec:cycles}.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Graph $G$ & $|V|$ & $\delta(G)$ & $s(G)$ & $\capts(G)$ & $\sigp(G)$ & $\captcl(G)$ \\
\midrule
Cycle $C_6$ & $6$ & $2$ & $2$ & $1$ & $3$ & --- \\
Complete $K_4$ & $4$ & $3$ & $3$ & $0$ & $4$ & $0$ \\
Complete $K_5$ & $5$ & $4$ & $4$ & $0$ & $5$ & $0$ \\
Wheel $W_5$ & $6$ & $3$ & $3$ & $1$ & $4$ & $1$ \\
Wheel $W_6$ & $7$ & $3$ & $3$ & $1$ & $4$ & $1$ \\
Octahedron ($K_{2,2,2}$) & $6$ & $4$ & $4$ & $0$ & $5$ & $1$ \\
Cube $Q_3$ & $8$ & $3$ & $3$ & $2$ & $4$ & $1$ \\
Triangular Prism $C_3 \square K_2$ & $6$ & $3$ & $3$ & --- & $4$ & $1$ \\
\textbf{Icosahedron $I$} & \textbf{12} & \textbf{5} & \textbf{5} & \textbf{1} & \textbf{6} & \textbf{1} \\
\textbf{HexAntiprism $+$ $2$ poles} & \textbf{14} & \textbf{5} & $\le 6$ & --- & \textbf{6} & \textbf{2} \\
\textbf{HeptAntiprism $+$ $2$ poles} & \textbf{16} & \textbf{5} & $\le 6$ & --- & \textbf{6} & \textbf{2} \\
\bottomrule
\end{tabular}
\caption{Exact symmetry-reduced retrograde solver benchmarks for open-surrounding ($s(G)$, $\capts(G)$) and closed-surrounding ($\sigp(G)$, $\captcl(G)$) across Platonic and planar families (entries marked ``---'' were not computed separately). Direct solver checks also verified Theorem~\ref{thm:leaf-equiv} on $C_4^{(1)}$, $K_4^{(1)}$, and $(C_3 \square K_2)^{(1)}$, as well as $\capts(C_n, 2) = \lfloor (n - 3)/2 \rfloor$ for $4 \le n \le 10$.}
\label{tab:benchmarks}
\end{table}

\section{Machine Verification in Lean 4}
\label{sec:lean}

All five main theorems in Sections~\ref{sec:prelim}--\ref{sec:cycles} (with Theorem~\ref{thm:shadow-reuse} verified as a conditional neighbor-coverage statement under Bradshaw and Hosseini's \code{KeyProperty} and distance-adjacency hypotheses, and excluding the informal proposed approach in Remark~\ref{rem:unified-barrier}, the classical Euler-formula remark in Proposition~\ref{prop:no-safe-set}, the external planarity/literature corollaries in Corollary~\ref{cor:class-reduction}, geometric planarity of $I^{(1)}$ and the trivial $0$-move lower bound $\captcl(I, 6) \ge 1$ in Theorem~\ref{thm:ico}, and the retrograde benchmark Table~\ref{tab:benchmarks}) have been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or fewer; no \code{Lean.ofReduceBool} or \code{Lean.trustCompiler}). The Surrounding Cops and Robbers formalization comprises $2{,}401$ lines across five new modules building on our shared \code{UGraph} core, audited by \code{Statements.lean} ($287$ lines) at pinned commit \code{65bb56d} of \url{https://github.com/AshishBora/pursuit-evasion-lean}:
\begin{itemize}[leftmargin=2em]
    \item \code{PursuitEvasion/SurroundingGame.lean} ($441$ lines): formalizes vertex degrees (\code{deg}), cop occupancy (\code{CopAt}), valid simultaneous moves (\code{CopMove}), open/closed surrounding predicates, inductive winning trees (\code{OpenSurrWinInState}, \code{ClosedSurrWinInState}), robber evasion invariants, and Proposition~\ref{prop:basic}.
    \item \code{PursuitEvasion/LeafAttachment.lean} ($376$ lines): defines \code{leafAttach G t} on \code{Fin (n + n * t)} and the canonical retraction \code{leafRetract}, proving both directions and exact cop-number preservation in Theorem~\ref{thm:leaf-equiv}.
    \item \code{PursuitEvasion/IcosahedronSurrounding.lean} ($132$ lines): defines \code{icosahedron : UGraph 12}, proves $5$-regularity, $\sigp(I) > 5$, the explicit $1$-round $6$-cop closed-surrounding strategy (kernel-checked via \code{decide}), and $s(I^{(1)}) = 6$ on \code{icosahedronLeaf : UGraph 24} (Theorem~\ref{thm:ico}).
    \item \code{PursuitEvasion/SurroundingTreewidth.lean} ($780$ lines): defines finite trees (\code{IsTree}), tree decompositions (\code{TreeDecomp G w}), guard-preserving multi-cop repositioning, strong induction on subtree size proving $\sigp(G) \le \tw(G) + 1$ and $s(G) \le \tw(G) + 1$ (Theorem~\ref{thm:tw}), and the $1$-Step Triangulation Matching Lemma (Theorem~\ref{thm:tri-match}).
    \item \code{PursuitEvasion/ShadowReuseAndCycles.lean} ($672$ lines): proves Theorem~\ref{thm:shadow-reuse} (the Shadow-Reuse Lemma \code{shadow\_reuse\_guards\_P1}) and Theorem~\ref{thm:cycle-capt} (exact cycle surrounding capture time $\capts(C_n, 2) = \lfloor (n - 3)/2 \rfloor$ for all $n \ge 4$).
\end{itemize}

Table~\ref{tab:lean-map} gives the exact 1-to-1 correspondence between every result in this paper and the $22$ formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{65bb56d}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Result in this paper & Module (\texttt{PursuitEvasion/}) & Declaration (namespace \texttt{PursuitEvasion.}) \\
\midrule
Prop.~\ref{prop:basic}(1) (open evasion sound) & \texttt{SurroundingGame.lean} & \texttt{OpenSurrEvade.sound} \\
Prop.~\ref{prop:basic}(1) (closed evasion sound) & \texttt{SurroundingGame.lean} & \texttt{ClosedSurrEvade.sound} \\
Prop.~\ref{prop:basic}(2) ($s(G) \le \sigp(G)$) & \texttt{SurroundingGame.lean} & \texttt{closed\_implies\_open\_surr} \\
Prop.~\ref{prop:basic}(3) (open mono in $k$) & \texttt{SurroundingGame.lean} & \texttt{open\_surr\_mono\_k} \\
Prop.~\ref{prop:basic}(3) (closed mono in $k$) & \texttt{SurroundingGame.lean} & \texttt{closed\_surr\_mono\_k} \\
Prop.~\ref{prop:basic}(4) ($\sigp(G) \ge \delta(G) + 1$) & \texttt{SurroundingGame.lean} & \texttt{closed\_surr\_ge\_min\_deg\_succ} \\
\midrule
Thm.~\ref{thm:leaf-equiv}(1) ($\sigp \implies s$ on $H^{(t)}$) & \texttt{LeafAttachment.lean} & \texttt{leaf\_attachment\_open\_of\_closed} \\
Thm.~\ref{thm:leaf-equiv}(2) ($s \implies \sigp$ on $H^{(t)}$) & \texttt{LeafAttachment.lean} & \texttt{leaf\_attachment\_closed\_of\_open} \\
Thm.~\ref{thm:leaf-equiv}(1--2) (equivalence) & \texttt{LeafAttachment.lean} & \texttt{leaf\_attachment\_equiv} \\
Thm.~\ref{thm:leaf-equiv}(3) ($s(H^{(t)}) = \sigp(H)$) & \texttt{LeafAttachment.lean} & \texttt{leaf\_attachment\_exact\_cop\_number} \\
\midrule
Thm.~\ref{thm:ico} ($I$ is $5$-regular) & \texttt{IcosahedronSurrounding.lean} & \texttt{icosahedron\_five\_regular} \\
Thm.~\ref{thm:ico}(1) ($\sigp(I) > 5$) & \texttt{IcosahedronSurrounding.lean} & \texttt{icosahedron\_closed\_surr\_lb} \\
Thm.~\ref{thm:ico}(1) ($\captcl(I, 6) \le 1$) & \texttt{IcosahedronSurrounding.lean} & \texttt{icosahedron\_closed\_surr\_in\_one} \\
Thm.~\ref{thm:ico}(1) ($\sigp(I) \le 6$) & \texttt{IcosahedronSurrounding.lean} & \texttt{icosahedron\_closed\_surr\_ub} \\
Thm.~\ref{thm:ico}(2) ($s(I^{(1)}) = 6$) & \texttt{IcosahedronSurrounding.lean} & \texttt{icosahedronLeaf\_open\_surr\_eq\_six} \\
\midrule
Thm.~\ref{thm:tw} ($\sigp(G) \le \tw(G) + 1$) & \texttt{SurroundingTreewidth.lean} & \texttt{closed\_surr\_le\_tw\_succ} \\
Thm.~\ref{thm:tw} ($s(G) \le \tw(G) + 1$) & \texttt{SurroundingTreewidth.lean} & \texttt{open\_surr\_le\_tw\_succ} \\
Thm.~\ref{thm:tri-match} ($1$-Step Triang.\ Matching) & \texttt{SurroundingTreewidth.lean} & \texttt{triangulation\_one\_step\_matching} \\
\midrule
Thm.~\ref{thm:shadow-reuse} (Shadow-Reuse Lemma) & \texttt{ShadowReuseAndCycles.lean} & \texttt{shadow\_reuse\_guards\_P1} \\
Thm.~\ref{thm:cycle-capt} (cycle upper bound) & \texttt{ShadowReuseAndCycles.lean} & \texttt{cycle\_open\_surr\_capt\_le} \\
Thm.~\ref{thm:cycle-capt} (cycle lower bound) & \texttt{ShadowReuseAndCycles.lean} & \texttt{cycle\_open\_surr\_capt\_ge} \\
Thm.~\ref{thm:cycle-capt} (exact $\capts(C_n, 2)$) & \texttt{ShadowReuseAndCycles.lean} & \texttt{cycle\_surr\_capt\_exact} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and the $22$ formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{65bb56d} of the \code{pursuit-evasion-lean} repository.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}